\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\GL}{\mathrm{GL}_2(\R)}
\newcommand{\editiondate}{12 November 2026}
\newcommand{\papertitle}{An improved cubic centering-gap bound for symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{\editiondate}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For origin-symmetric decagons near the affine-regular hexagon, we
give a new family whose Banach--Mazur distance and optimal linear
sandwich maps are determined exactly. The construction moves one
inner contact into the interior of an edge. Conditional on stated
predecessor results, the actual unrestricted and centered vertex-index
minima reduce to two scalar minimizations. Their comparison yields
the intrinsic cubic lower bound \((36+35\sqrt2)/48\). We also compute
the cubic coefficient across the containment and gauge switches in the
earlier shortened-split family.
\end{abstract}
\PaperAssuranceStatus{These results are provisional. The written metric
proof and an AI component review support the exact distance and map
classification. The index and gap proofs also rely on specified earlier
results. Exact finite checks test contact identities, containment, and
cost expansions. Treating the claims as established still requires
further verification of the continuous arguments and of the premises
used by the index proof. Qualified human mathematical examination and
formal proof verification are undocumented.}

\section{The cubic question}
For an origin-symmetric planar convex body \(K\), let
\(N_K(x)=\inf\{t>0:x\in tK\}\) be its gauge. The vertex index \(V(K)\)
is the infimum of the sum of the gauges of the extreme vertices of
an enclosing convex polygon \cite{bl}. Write \(W(K)\) for the same
infimum over origin-symmetric quadrilaterals. Put \(e_1=(1,0)\),
\(e_2=(0,1)\), and \(H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}\).
We use the untranslated linear convention
\[
 \delta(K)=d_{\rm BM}(K,H)-1
 =\inf\{\lambda-1:H\subseteq LK\subseteq\lambda H,\ L\in\GL,\ \lambda\ge1\}.
\]
The intrinsic cubic coefficient for decagons is
\begin{equation}\label{eq:limsup}
 C_{10}^{(3)}=\lim_{\varepsilon\downarrow0}
 \sup_{\substack{K\ \text{origin-symmetric with ten extreme vertices}\\
                 0<\delta(K)<\varepsilon}}
 \frac{W(K)-V(K)-\delta(K)^2/4}{\delta(K)^3}.
\end{equation}
The shortened-split construction gives a lower bound
\(c_0=(11\sqrt2+4)/16\) and leaves the sharp upper value open
\cite[Corollary 1.3 and \S6]{split}. Its unrestricted comparison
has one radius at one. That comparison can cease to be optimal when
the opposite radius meets the split-side cap or the active gauge
at the other corner changes. We resolve both switches by comparing
arbitrary enclosing quadrilaterals with ones whose two radial vertices
lie on the rays through \(v\) and \(-v\). The transverse and side slack
penalties pay for the containment correction.

We then move the inner contact at \(e_2\) to the interior of a side.
Subtracting six exact contacts proves rigidity of the new sandwich
map, even for competitors displaced by much less than \(h\). The
same enclosure comparison, together with strict first-order gaps in
the other orientations, gives the actual two minima. Their separate
radial optimizations yield the improved coefficient.

\paragraph{Premises for the index comparisons.}
We use the following results from the author's provisional preprints.
\begin{description}
\item[(H1)] \(V(H)=W(H)=C_*=3+2\sqrt2\), and every genuine pentagon
 enclosing \(H\) costs at least six \cite[Theorem 1.1 and \S5]{hex}.
\item[(H2)] Up to the three hexagon orientations and cyclic labeling,
 every minimizing quadrilateral of \(H\) is one of the family
 parameterized by \(Q,S\ge1\) and \(Q+S=1+\sqrt2\)
 \cite[Lemma 3.1]{oct}. The coordinate form used here is the diagonal
 orientation described in \cite[\S1]{split}.
\end{description}
We also use the actual-enclosure lower comparisons inside the proof of
\cite[Proposition 4.1]{nolinear}, with the hypotheses and source
equations specified in Section~\ref{sec:minima}. The metric proof uses
only the construction and its six contacts.

Set
\[
\begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad \tau=r-1,\quad s_0=2-r,\quad B=T/2,\\
 m_0=G+r/2,\quad z_*=T^2/4,\quad a_c=(9+8r)/4,\quad b_*=33/4-5r .
\end{gathered}
\]

\begin{theorem}[The two switches]\label{thm:switches}
Assume the index premises. In the shortened-split family of
\cite[\S1]{split}, on any compact parameter rectangle with \(a>T\),
the actual centering gap is \(h^2/4+c_{\rm sw}(a,b)h^3+O(h^4)\),
where
\[
 c_{\rm sw}(a,b)=\frac{18+11r}{16}-\frac{s_0a+Gb}{8}
                 -T\max\{0,(a_c-a)/T^2,T(b_*-b)\}.
\]
The remainder is uniform on the rectangle. Over the stated parameter
regime the unique maximum of \(c_{\rm sw}\) is \(c_0\) at
\((a_c,b_*)\).
\end{theorem}

\begin{theorem}[Changed inner contact]\label{thm:contact}
Fix \(0<\beta<r/3\). For bounded \(a,b\) and sufficiently small
\(h>0\), the body in Section~\ref{sec:metric} is a genuine decagon
with \(\delta(K)=h\). The optimal sandwich maps are exactly
\(\Phi M\) with \(\Phi H=H\), where \(M\) is the displayed
map of that section.

Assume the index premises. On the path
\(a=a_c+\beta G/2+\sqrt h\), \(b=b_*+\beta s_0/2+\sqrt h\),
the actual unrestricted and centered minima are the scalar minima
of \(F_h(1,Z-1)\) and \(F_h(Z/2,Z/2)\), respectively, on a fixed
small interval about \(T\). Their difference is
\[
 W(K)-V(K)=\frac{h^2}{4}
   +\left(c_0+\frac{6r+1}{8}\beta\right)h^3
   -\frac12h^{7/2}+O(h^4).
\]
\end{theorem}

\begin{corollary}\label{cor:bound}
Under the index premises,
\[
 C_{10}^{(3)}\ge\frac{36+35\sqrt2}{48}.
\]
\end{corollary}

\section{Contact quadrilaterals and the two switches}\label{sec:switches}

\subsection{The actual-enclosure comparison}
Use a decagon with consecutive generators \(e_1,v,e_2,z,w,-e_1\) and their negatives, with
\[
v=(A,D),\quad A=1-xh+O(h^2),\quad D=1-(x+r)h+O(h^2),
\quad z=(-s,1-s+smh),
\]
\[s=s_0+bh+O(h^2),\qquad m=m_0+O(h),
\]
and \(w=(-1+gh,\Gamma gh)\) with \(\Gamma=G-ah\) and \(g\) bounded and in \([1,r]\) to leading order. In the applications below \(g=r-h\) or \(g=1\). Define \(n_u=(-1+mh,1)\), and let \(n_\ell\) be the row with value one at \(z,w\). With \(L=A-D\), the radial contact quadrilateral has corners
\[
p(Q,S),-Qv,-p(S,Q),Sv,\qquad
p(Q,S)=\frac{(AS(LQ-1),DQ(1+LS))}{AQ+DS-1}.
\]
The radial vertices are \(-Qv,Sv\). The other two vertices, called stars,
are \(p(Q,S),-p(S,Q)\). Here \(p(Q,S)\) is the intersection of the line
through \(-Qv,-e_1\) with the line through \(Sv,e_2\). In a nearby actual
quadrilateral in this orientation, a slot is the vertex corresponding
to one of these four positions in cyclic order.

Write \(Z=Q+S\) and \(F_h(Q,S)=Z+n_u p(Q,S)+n_u p(S,Q)\). Near the entire diagonal limiting family, the only possible extra star gauge is \(n_\ell\) or its negative at the opposite star. Indeed the limiting stars have nonzero coordinates of opposite signs, so the coordinate gauges and the short split form \((-1,1/G)\) have uniform strict gaps from \((-1,1)\) there. The two forms agree at \(z\), so
\[
n_u-n_\ell=k_h(z_y,s),\qquad
 k_h/h\longrightarrow (m_0-Tg_0)/\tau>0
\]
when \(g\to g_0\in[1,r]\). For the limit, evaluate the difference at \(w\), use \(n_\ell w=1\), and divide by \((z_y,s)w\to-\tau\). The actual contact cost is thus
\[
L_h(Q,S)=F_h(Q,S)+k_h\bigl([-D_g(Q,Z)]_++[-D_g(S,Z)]_+\bigr),
\qquad D_g(Q,Z)=(z_y,s)p(Q,Z-Q).
\]
For \(Q\le S\) the second hinge vanishes uniformly near the limiting segment, since at \(h=0\), \(D_g(Q,Z)=(Q-\tau Z)/(Z-1)\) and \(S\ge Z/2>\tau Z\). The first hinge is nonincreasing in \(Q\) at fixed \(Z\) on a fixed neighborhood of the equality segment, since \(\partial_Q D_g=1/(Z-1)>0\) at \(h=0\). It has one zero \(Q_g(Z)\) near \(\tau Z\), with uniformly bounded derivative in \(Z\).

To compare an actual diagonal quadrilateral \((u,q,\tilde u,t)\), use the coordinates and anchor rows in \cite[\S3.2]{split}. Thus \(q=-Qv+d_h\xi(1,-1)\), \(t=Sv+d_h\zeta(1,-1)\), \(d_h=AD/[(A+D)(A+D-1)]\), and the radial sum of gauges is at least \(Z+(|\xi|+|\zeta|)/3\). Also \((1-Q)_+\le|\xi|\), \((1-S)_+\le|\zeta|\). For the first star, write \(u=\pi(q,t)+\mathcal U^{-1}\mathbf s\), where \(\mathbf s=\mathcal Uu-b_0\ge0\) is the vector of anchor residuals and \(\pi=\mathcal U^{-1}b_0\). The two sides through \(u\) put \(-e_1,e_2\) inside precisely when their respective anchor tests hold:
\[\mathcal U=\begin{pmatrix}q_y&-q_x-1\\1-t_y&t_x\end{pmatrix},\qquad b_0=\binom{-q_y}{t_x},\qquad\mathcal Uu\ge b_0.\]
At \(h=\xi=\zeta=0\), the determinant is \(1-Z\), and the row \((-1,1)\) is the sum of the rows of \(\mathcal U\) divided by \(Z-1\). The signed opposite star has the reflected formula with \((-t,-q)\) and \(\mathbf s'\ge0\). For both \(n_u,n_\ell\), the two dual weights tend to \(1/(Z-1)>0\). Consequently the gauge bound for each star includes a common positive constant times its total anchor residual, even when the selected form changes. The transverse derivatives of the sum of the two \(n_u\pi\) terms cancel at \(h=0,\xi=\zeta=0\), as shown there for every \(Z\ne1\). Shrink fixed neighborhoods to absorb the small derivative of this sum into the radial penalty. The extra hinge terms change by at most \(O(h)(|\xi|+|\zeta|)\), since \(n_u-n_\ell=O(h)\) and the intersections are uniformly Lipschitz. Thus, for some common \(c>0\),
\[
\operatorname{cost}_K(P)\ge L_h(Q,S)+cE,\qquad E=|\xi|+|\zeta|+\|\mathbf s\|_1+\|\mathbf s'\|_1.
\]
The actual corners differ from their four radial contact counterparts by \(O(E)\), since the two anchor matrices are uniformly invertible.

\paragraph{Containment correction.}
Write \(p=p(Q,S)\) and \(p'=p(S,Q)\). The two split-side determinants are those immediately preceding equation (4.2) in \cite[\S4.1, p.~8]{split}:
\[\begin{aligned}\det(-Qv-p,w-p)&=\frac{AghZ\{\Gamma-Q(\Gamma A-D)\}}{AQ+DS-1},\\
\det(Sv+p',-w+p')&=\frac{AghZ\{\Gamma-S(\Gamma A-D)\}}{AS+DQ-1}.\end{aligned}\] They are positive factors comparable to \(h\) times \(C_h-Q\) or \(C_h-S\), with \(C_h=\Gamma/(\Gamma A-D)\). The actual determinants are nonnegative, so the violation of either cap is \(O(E/h)\). In particular, after ordering \(Q\le S\) by central inversion, increase \(Q\) at fixed \(Z\) to \(Q'=\max(Q,1,Z-C_h)\). The increase is \(O(E/h)\), and \(Q'\le Z/2\) in a fixed small neighborhood of \(Z=T\), since \(C_h\to r>T/2\). This correction can only decrease the hinge. The increase in \(F_h\) is at most \(O(h^2)(Q'-Q)\), by the product derivative below, and therefore is at most \(O(h)E\). The corrected radial quadrilateral is feasible: the four anchor contacts have interior weights at the limit, the two radial points are on opposite segments, the insertion has strict limiting side slack, and the two additional split tests are exactly the cap tests. Strict convexity holds uniformly on the limiting segment. Thus the actual cost is at least the corrected radial cost, with strict excess if \(E>0\).

On the feasible radial interval \(\max(1,Z-C_h)\le Q\le Z/2\), the derivative of \(F_h\) with respect to \(Q\) is positive for \(Q<Z/2\) and \(O(h^2)\). While the first hinge is positive its derivative is at most \(-ch\), and after it vanishes the objective increases. Therefore the exact optimal radial pair at fixed \(Z\) is
\[
Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad S^\sharp(Z)=Z-Q^\sharp(Z).
\]
The centered minimum within this orientation is obtained from \(Q=S=Z/2\): the cap and gauges have strict slack there and the same lower comparison applies to any centered actual quadrilateral since \(Q=S\) in its raw coordinates.

\subsection{Cubic optimum in the shortened-split family}

For the earlier family take \(g=r-h\), \(s=s_0+bh\), \(m=\Gamma-1+1/s\) and
\[A=\frac{1-h^2/(1-\Gamma h)}{1+h},\qquad D=1+h-\Gamma hA.\]
Keep \(a,b\) on compact rectangles with \(a>T\). The shortened-split metric proof uses \(1-a\tau<0\) for the split outer strip, and all other contact and turn tests are unchanged. Hence \(\delta=h\) there. The actual minima are localized by H1/H2 as in \cite[\S3.1]{split}. Its competing-orientation transfer only needs the first-order jets, which are unchanged on these rectangles, and the centered trial remains valid. This applies the preceding reduction to the actual global minima.

Let \(Z_e\) minimize \(F_h(1,Z-1)\) and let \(Z_c\) minimize \(F_h(Z/2,Z/2)\) on a fixed small interval about \(T\). Both have drift \(z_*h+O(h^2)\) from \(T\) by the common first-order cost. At \(Z_e\),
\[
 Z_e-C_h-1=\frac{a_c-a}{T^2}h+O(h^2),\qquad
 Q_g(Z_e)-1=T(b_*-b)h+O(h^2).
\]
The first is the published cap expansion. The second follows from \(\partial_Q D_g\to1/r\) and \(D_g(1,Z_e)=T(b-b_*)h/r+O(h^2)\), by the numerator immediately preceding equation (4.3) in \cite[\S4.2, p.~8]{split}. Thus \(Q^\sharp(Z_e)=1+qh+O(h^2)\), where \(q=\max\{0,(a_c-a)/T^2,T(b_*-b)\}\).

At fixed \(Z\), the product increment \(QS-(Z-1)=(Q-1)(S-1)\) is \(\tau qh+O(h^2)\) at \(Z_e\). The product derivative is \(T^2h^2+O(h^3)\) there, giving the penalty \(T q h^3+O(h^4)\), since \(\tau T=1\). The function \(J(Z)=F_h(Q^\sharp(Z),S^\sharp(Z))-F_h(1,Z-1)\) is Lipschitz with constant \(O(h^2)\) on the interval. This follows from the product integral, the uniform Lipschitz bound for the maximum defining \(Q^\sharp\), and the \(O(h^2)\) bounds for the product derivative and its first derivatives there. If \(f(Z)=F_h(1,Z-1)\) has \(f''\ge\kappa>0\) and \(Z_V\) minimizes \(f+J\), then
\[\frac{\kappa}{2}|Z_V-Z_e|^2\le J(Z_e)-J(Z_V)\le Ch^2|Z_V-Z_e|.\]
This gives \(|Z_V-Z_e|=O(h^2)\) and an \(O(h^4)\) error in evaluating the combined minimum at \(Z_e\). The centered and endpoint relaxed values have the gap expansion of \cite[(1.6)]{split} uniformly on bounded closed parameter rectangles. Indeed the scalar formulas are analytic near \(h=0, Z=T\), their denominators stay away from zero, and their common limiting curvature is positive. The analytic minimizer and product calculations in \cite[\S\S1, 4 and 5]{split} thus give the same coefficient identities and uniform \(O(h^4)\) remainder without the cap and gauge inequalities. The thresholds in \cite{split} govern attainment by the original endpoint enclosure. Here the preceding switch calculation determines the actual endpoint value, yielding Theorem~\ref{thm:switches}. If \(u=a_c-a\), \(v=b_*-b\), then \(u\le T^2q\) and \(v\le q/T\). The gain over \(c_0\) is at most
\[
 q(s_0 T^2+G/T)/8-Tq=-3Tq/4.
\]
If \(q=0\), both deficits are nonpositive and the gain vanishes only when both are zero. This proves the stated maximum within the published family.

\section{A different inner contact}\label{sec:metric}

Fix \(0<\beta<r/3\) and take \(g=1\). For bounded \(a,b\), set
\[
\begin{gathered}
 P=1+h,\quad \Gamma=G-ah,\quad \sigma=s_0+(b+s_0-\beta\tau)h,\\
 U_y=1+\beta h-\beta h^2/\sigma,\quad d=\frac{\Gamma h U_y}{1+\Gamma\beta h},\\
 M=\begin{pmatrix}P&\beta h\\d&U_y\end{pmatrix},\quad
 C=(1-h^2/(1-d),P),\quad J=(-\sigma,P-\sigma),\\
 v=M^{-1}C,\quad z=M^{-1}J,\quad w=(-1+h,\Gamma h),\qquad
 K=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
\end{gathered}
\]
All denominators are nonzero for small \(h\) and the formulas are analytic. The jets below give \(A=1-(1+\beta)h+O(h^2)\), \(D=1-(T+\beta)h+O(h^2)\), \(s=s_0+bh+O(h^2)\), and \(m=m_0+O(h)\). The same cyclic order as in \cite[\S2]{split} follows from the ray determinants, with limiting positive values \(1,1,s_0,\tau\) and the last determinant \(\Gamma h\). The turns at \(v,e_2\) tend to \(1,s_0\); those at \(z,w,-e_1\) are
\[
sh\{m-(\Gamma-1)-mh\},\quad h\{(\Gamma-1)(1-s)-smh\},\quad h\{D+\Gamma(1-A)\}.
\]
Their leading coefficients are \(s_0(m_0-T),T\tau,1>0\). Opposite turns agree. Thus the ten vertices are genuine and the consecutive segments are boundary edges.

Write \(E=M e_1=(P,d)\), \(U=M e_2=(\beta h,U_y)\), and \(E_w=M(-w)\). With \(L_*=P+\Gamma\beta h\), the definition of \(d\) gives \(E+\Gamma U=L_*(1,d/h)\), so \(E_w=E-hL_*(1,d/h)\). The point \(e_1\) lies in the interior of \([E,E_w]\) with weight \(1/L_*\) on \(E_w\). The point \((1,1)\) lies on \([E,C]\) with weight \((1-d)/(P-d)\) on \(C\). The point \(e_2\) lies on \([U,J]\) with weight \(\beta h/(\sigma+\beta h)\) on \(J\), since \(\sigma U_y+\beta h J_y=\sigma+\beta h\). By symmetry this proves inner containment. For the outer strips \(|x|,|y|,|y-x|\le P\), the rows \(E_x=C_y=J_y-J_x=P\) are exact. The other rows have strict limiting slack except near those same hexagon faces. Specifically \(E_x-E_y=P-d<P\), \(0<C_x<1\), \(U_y=1+\beta h+O(h^2)<P\) and \(U_y-U_x=1-\beta h^2/\sigma<P\). At \(E_w\), \((E_w)_x=1+O(h^2)\), \((E_w)_y=O(h^2)\). The remaining rows at \(J\) have strict limiting slack. This gives \(H\subset MK\subset PH\).

The three exact inner supporting edges are genuine by the established convexity and adjacency. Normalized to value one, their outward normals tend to \((1,-1/G),(1,0),(-1,1)\) respectively. For example the second normal is \((1-d,h)/(P-d)\) and the third is \((-1+h/\sigma,1)\). \paragraph{Exact contact subtraction.}
Apply the compactness argument of \cite[\S2]{split}. If arbitrarily small parameters admit another map at factor at most \(P\), write it after a fixed symmetry as \(L_j M\), with \(L_j\to I\). Uniform bounds on \(L_j,L_j^{-1}\) follow from the two sandwiches. Unless the maps are symmetry equivalents, subtract the six exact finite contacts and divide by \(\|L_j-I\|>0\). Along a subsequence write the unit limit as \(X=\left(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\right)\). The outer rows and inner supports, using \(L_j^{-1}=I-(L_j-I)+O(\|L_j-I\|^2)\), give
\[
x\le0,\quad q+t\le0,\quad s_0(x-q)+\tau(t-y)\le0,\quad
q\le Gx,\quad x+y\ge0,\quad t-y\ge0.
\]
The outer third row forces \(x=q\) and \(t=y\) since \(x-q\ge(1-G)x\ge0\). The first and fourth then give \(x=q=0\), and the remaining rows give \(t=y=0\). This contradiction does not compare the displacement with \(h\). Symmetries of \(H\) preserve the exact outer contact at \(P\). Therefore \(\delta=h\), with all optimal maps \(\Phi M\) for \(\Phi H=H\).

\section{Global minima for the new family}\label{sec:minima}

Removing \(\pm z\) leaves an octagon within \(O(h^2)\) of the generic normal form (13) of \cite{nolinear}, with its parameters \((\alpha,\beta_{\rm old},\gamma,\delta_{\rm old})=(-1-\beta,-T-\beta,1,G)\). The common inball yields inclusion of that old octagon in \((1+O(h^2))K\). The coordinate forms of the old and new bodies differ by \(O(h^2)\). The old long form is \((-1+Th+O(h^2),1)\). Its second coefficient matches \(n_u\) exactly near the \(e_2\) radial slots, and its first coefficient matches \(n_\ell\) to \(O(h^2)\) near the \(-e_1\) radial slots: this follows by evaluating \(n_\ell\) at \(w=(-1+h,\Gamma h)\), since \(n_{\ell,y}=1+O(h)\). The old short form has first coefficient \(-1\) and differs from the new short form only by \(O(h)\) in the second coefficient; it has a strict limiting gap near the \(e_2\) radial slots. The unique limiting star forms in these orientations are the old coordinate forms, as in \cite[\S3.3]{split}. Thus the same one-sided gauge transfer gives loss \(O(h^2)+O(h)|p_\perp|\) at each bounded radial slot and \(O(h^2)\) at each star, where \(p_\perp=o(1)\) along a localizing sequence. The dilation contributes \(O(h^2)\) to the bounded costs.

As in the source argument, the bounds are for every nearby actual enclosing quadrilateral of the old octagon. Use the bounds before minimization in \cite[\S\S3.2, 4.1 and 4.2, equations (11), (18), (20)--(22)]{nolinear}, including its full-objective clipping and square completion. Substituting the displayed parameters into equation (15) gives the first coefficients for the two competing orientations:
\[
 \kappa_0=B[1-2T-\beta+(3+r)],\qquad
 \kappa_1=B[T-2-\beta-r].
\]
The diagonal coefficient at \(Z=T\) is \(\kappa_d=B(-T+2\beta)\), by the common first-order radial cost below. Subtracting gives
\[
 \kappa_0-\kappa_d=B(3-3\beta)>0,\qquad
 \kappa_1-\kappa_d=B(r-3\beta)>0.
\]
The centered diagonal contact quadrilateral at \(Z=T\) has strict cap and gauge slack and yields the upper comparison \(C_*+\kappa_dh+O(h^2)\). The two positive gaps exclude actual minimizing sequences in the other orientations by the one-sided gauge transfer. This comparison works for both \(V\) and \(W\). H1/H2, the common inball and a centered trial tending to \(C_*\) give attainment and localization as in \cite[\S3.1]{split}. Each actual extreme vertex costs at least one. To exclude triangles, let \(\lambda_i>0\) be the barycentric weights of the origin for an enclosing triangle with vertices \(p_i\). The \(i\)-th barycentric coordinate of \(-p_i/N_K(p_i)\in K\) is nonnegative, so \(N_K(p_i)\ge1/\lambda_i-1\). Summing gives at least six by Cauchy--Schwarz \cite[Lemma 2.2]{nolinear}. Thus only four and five vertices can minimize. The common inball gives local uniform convergence of gauges, and a common outer radius bounds the vertices of bounded cost. Compactness gives attainment after removing redundant vertices. In the limit as \(h\) tends to zero a genuine five-vertex enclosure would contradict H1. A redundant limiting vertex could be deleted to decrease the cost below \(C_*\), which also contradicts H1. The resulting limiting four-vertex enclosures belong to H2. The diagonal comparisons in Section~\ref{sec:switches} therefore apply to the actual global minima. In particular the centered branch is exact throughout the stated parameter ranges.

\section{Cost and threshold shifts}\label{sec:expansion}

For the expansions let \(x=1+\beta\), \(L=A-D=rh+\ell_2h^2+O(h^3)\), and \(m=m_0+\mu h+O(h^2)\). Expanding the inverse map for \(v,z\), or using \(Mv=C\), \(Mz=J\), gives
\[
\begin{aligned}
d&=Gh+(-a-GT\beta)h^2+O(h^3),\\
A&=1-xh+\beta(G+\beta)h^2+O(h^3),\\
D&=1-(x+r)h+\{G+a+\beta(GT+G+T+\beta+1/s_0)\}h^2+O(h^3),\\
s&=s_0+bh+O(h^2),\\
\mu&=-a-b/s_0^2+\beta(-GT+\tau/s_0^2),\\
\ell_2&=-G-a-\beta(T+GT+1/s_0).
\end{aligned}
\]
For instance, the first-order term of \(-z_x\) is obtained from \(\sigma=s_0+(b+s_0-\beta\tau)h\) and the first-order determinant \(1+(1+\beta)h\). The equation \(J_y-J_x=P\) then gives the displayed \(\mu\). The common zeroth and first terms of both radial branches are
\[
 F_0(Z)=Z+2Z/(Z-1),\qquad f_1(Z)=\frac{Z[2x+r-m_0(Z-1)]}{(Z-1)^2}.
\]
Here \(F_0''(T)=r\), \(f_1(T)=\kappa_d\), and \(z_1=-f_1'(T)/r=z_*+\beta G/2\). Positive curvature on a fixed small interval about \(T\) and opposite derivative signs at its endpoints give separate interior stationary radii \(Z_e,Z_c=T+z_1h+O(h^2)\). All expansions are uniform on compact \(a,b\) sets at fixed \(\beta\).

At the relaxed endpoint \((Q,S)=(1,Z_e-1)\), the first cap margin and the first tie residual are
\[
\begin{aligned}
 C_h-(Z_e-1)&=\frac{a-a_c-\beta G/2}{T^2}h+O(h^2),\\
 D_g(1,Z_e)&=\frac{T}{r}(b-b_*-\beta s_0/2)h+O(h^2).
\end{aligned}
\]
For the cap expand \(\Gamma A-D=T+(-a-Tx+r)h+O(h^2)\). For the tie, the numerator of \(D_g(1,Z_e)\) over \(A+D(Z_e-1)-1\) is \(z_y A(Z_e-1)(L-1)+sD[1+L(Z_e-1)]\). Its first coefficient is \(Tb-\tau z_1+2-3r\), since the direct \(x\) term cancels by \(r\tau=s_0\); substituting \(z_1\) gives the displayed threshold. The denominator tends to \(r\). Take
\[
 a=a_c+\beta G/2+\sqrt h,\qquad b=b_*+\beta s_0/2+\sqrt h.
\]
Both margins at the actual optimized endpoint are positive of order \(h^{3/2}\); the tie margin in the gauge is of order \(h^{5/2}\) since \(k_h\) is comparable to \(h\). Hence the endpoint is attainable and has the indicated actual gauges. The lower bound of Section~\ref{sec:switches} together with the minimum of the unrestricted relaxed endpoint (positive product derivative) proves the exact global \(Q=1\) reduction on this path. The centered quadrilateral at its own minimizing radius remains feasible with the indicated gauges.

For completeness the product derivative is computed from the following rational form, using \(\Pi=QS\) and \(\theta=1-mh\):
\[
\begin{gathered}
 F_h=Z+\frac{N_0+N_1\Pi}{L_0+L_1\Pi},\quad
 N_0=Z^2(\theta A^2+D^2)-Z(\theta A+D),\quad
 N_1=(A+D)ZL(D-\theta A),\\
 L_0=ADZ^2-(A+D)Z+1,\qquad L_1=L^2,\qquad
 \partial_\Pi F_h=\frac{N_1L_0-N_0L_1}{(L_0+L_1\Pi)^2}.
\end{gathered}
\]
On a fixed interval about \(T\) the denominator stays positive, and \(\partial_\Pi F_h=h^2 k_2(Z)+h^3 k_3(Z)+O(h^4)\), with smooth bounded remainders and no dependence of either coefficient on \(\Pi\). The leading \(k_2\) uses \(r,m_0\) and is as in \cite[\S5]{split}, with \(k_2(T)=T^2\), \(k_2'(T)=-G\). This supplies the derivative bounds used in Section~\ref{sec:switches}. For the change in \(k_3(T)\), its coefficients of \((x,\mu,\ell_2)\) are \((-T^2,Tr,-Tr/2)\). To obtain them, the \(h^3\) coefficient in \(N_1\) is
\[
 Z\{-(2x+r)r(m_0-r)+2r(\mu-m_0x-\ell_2)+2\ell_2(m_0-r)\}.
\]
Also \([h]L_0=-(2x+r)Z(Z-1)\), \([h^3]L_1=2r\ell_2\), and \([h]N_0=-Z^2(4x+2r+m_0)+Z(2x+r+m_0)\). Substituting at \(Z=T\) gives the stated coefficients. From the jets, \(\Delta\mu-\Delta\ell_2/2=-T\beta/(2r)\), so \(\Delta k_3(T)=-3T^2\beta/2\) relative to \(\beta=0\) at fixed \(a,b\).

At the common trial radius \(Z=T+z_1h\), integrate the product derivative from \(Z-1\) to \(Z^2/4\). The width is \(\tau^2/4+\tau z_1h/2+O(h^2)\). Separate radial reoptimization changes each cost by \(O(h^4)\), since each stationary radius differs from the trial by \(O(h^2)\) and the curvatures are bounded. Therefore the cubic term at fixed \(a,b\) equals the shortened-split coefficient plus
\[
 \frac{\tau^2}{4}(-3T^2\beta/2-G^2\beta/2)+\frac{\tau T^2G\beta}{4}
 =\frac{6r+3}{8}\beta.
\]
The two threshold shifts subtract \(s_0G\beta/8=\beta/4\), and the two \(\sqrt h\) drifts contribute \(-h^{7/2}/2\). Thus for the specified path
\[
 W(K)-V(K)=\frac{h^2}{4}+\left(c_0+\frac{6r+1}{8}\beta\right)h^3-\frac12h^{7/2}+O(h^4).
\]
Together with the exact metric this gives a strict improvement for every fixed admissible \(\beta\); for example \(\beta=1/4\) yields \((9+28r)/32\). Take the small-\(h\) limit for each fixed \(\beta\) before taking the supremum over \(\beta<r/3\). The resulting lower bound is \(c_0+(12+r)/24=(36+35r)/48\). At \(\beta=r/3\), \(\kappa_1=\kappa_d\), and the proof requires no result at that tie.

\Needspace{8\baselineskip}
\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The results concern sufficiently small \(h>0\). In the changed-contact
construction, the limit in \(h\) is taken for each fixed \(\beta\).
Both the small-\(h\) range and the \(O(h^4)\) constants may depend on
\(\beta\). The first-order separation \(\kappa_1-\kappa_d=B(r-3\beta)\)
tends to zero as \(\beta\uparrow r/3\). The sharp
upper coefficient and effective parameter cutoffs remain open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical
Research Public Release Standard}, version 2.6, editorial edition 2,
and its organization and readability companion \cite{aimr,guide}.
The claims are provisional analytic candidates. The metric claim uses
the written contact and compactness argument. The index claims also
use the stated predecessor results. Exact finite checks test specified
contact identities, geometry at trial radii, and coefficient expansions.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility
for the work. Codex and participating AI subtasks helped develop the
construction, proof, checks and manuscript. ChatGPT provided adversarial
component review of the preceding proof note, checked the metric
argument and supported the index conclusions under the stated premises.
Claude (Anthropic) independently tested the Revision 1 construction and
minima numerically, then reconstructed the written argument in a scoped
follow-up. A separate ChatGPT reviewer reconstructed the Version~1 argument
from the article before examining the support, then assessed the proof and
exposition. The companion report records the review scopes and corrections.
The extent of the author's own technical examination is undocumented.
No qualified human mathematical examination or formal proof verification
is documented.

\paragraph{Tools and supporting material.}
The support ZIP contains the exact arithmetic checkers and the
Verification and Reproducibility Report. Its \path{README.md} links
to the report and offline replay instructions.
\par\smallskip\noindent{\small
\path{PLANAR_DECAGON_CUBIC_CONTACT_SHIFT_SUPPORT_V1_20261112.zip}\par
\path{report/PLANAR_DECAGON_CUBIC_CONTACT_SHIFT_VERIFICATION_REPORT_V1_20261112.pdf}}

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0.
Third-party material retains its own terms. Please identify the edition
and affected statement when reporting a correction at
\url{https://tally.so/r/XxVr7O}.

\Needspace{9\baselineskip}


\begin{thebibliography}{99}
\bibitem{bl}
K. Bezdek and A. E. Litvak, \emph{On the vertex index of convex bodies},
Adv. Math. \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
\bibitem{split}
R. Barritz, \emph{A cubic centering-gap coefficient above one for symmetric
decagons}, Version 1, 11 November 2026.
\href{https://doi.org/10.5281/zenodo.24146305}{doi:10.5281/zenodo.24146305}.
\bibitem{hex}
R. Barritz, \emph{The vertex index of the affine-regular hexagon},
Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{oct}
R. Barritz, \emph{Symmetric octagons with vertex index above the hexagonal
value}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{nolinear}
R. Barritz, \emph{No linear centering gap for octagons near an affine-regular
hexagon}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23924824}{doi:10.5281/zenodo.23924824}.
\bibitem{aimr}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R)}, version 2.6, editorial edition 2 (2026).
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{guide}
R. Barritz, \emph{Organization and readability of mathematical papers prepared
with AI}, Version 1 (2026).
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}